\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Minimum-density redundant locating-dominating sets on the king grid}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\title{Minimum-density redundant locating-dominating sets\\ on the king grid}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 13, 2026}
\begin{document}
\maketitle

\begin{abstract}
The minimum density of a redundant locating-dominating set on the infinite
king grid is $5/16$. Each sensor watches its own site and the eight
king-adjacent sites. The surviving sensors locate an intruder's exact
site even after any one sensor fails. This closes the interval from Jean and Seo's
$3/11$ lower bound to their periodic construction of density $5/16$.
Up to translation and interchange of axes, two families account for every
doubly periodic optimum. One consists of bands with an independent binary
choice per band. The other occupies every even-even site and places
sensors on alternate rows of the scaled odd-odd sublattice, with an
independent alternating phase on each such row. Each family contains
uncountably many singly periodic optima. For an arbitrary redundant set,
the density tends to $5/16$ exactly when the fraction of four-by-four
windows outside the two families tends to zero. An integer strip potential
certifies the lower bound, and two exhaustive checks verify the local
patterns from which we derive the classification.

This work has not yet been reviewed by experts. The proof, computations,
code and text were produced by AI models from OpenAI and Anthropic,
working under the author's direction.
\end{abstract}
\medskip


\section{Introduction}

How sparsely can sensors be placed on an infinite chessboard and still
pinpoint an intruder after one sensor fails? Slater introduced
locating-dominating sets for facility safeguards and later introduced
the study of single-fault tolerance~\cite{slater-location,slater-fault}.
Jean and Seo introduced the redundancy variant, which tolerates a
single sensor's removal. They determined the minimum densities on the
hexagonal and triangular grids and bounded the minimum on the square
grid~\cite[Theorems~18--20, arXiv v1]{jean-seo-redundant}.

The king grid $K$ has vertex set $\mathbb Z^2$ and edges between sites at
maximum-norm distance one. Write $B(u)$ for the closed neighborhood of
a site $u$, consisting of $u$ and its eight neighbors. A sensor at $u$
detects an intruder in $B(u)$ and distinguishes an intruder at $u$
from one at an adjacent site.

The sensor set $S$ is \emph{locating-dominating} if every site
$u$ outside $S$ has a nonempty signature $B(u)\cap S$, distinct from
the signature of every other site outside $S$. At a site in $S$, the
sensor reports an intruder on its own site directly. The set is
\emph{redundant} if it is locating-dominating as placed and after
removing any one sensor. After a removal the vacated site counts as
outside the remaining set.

For $Q_n=[-n,n]^2\cap\mathbb Z^2$, write
$\rho_n=|S\cap Q_n|/|Q_n|$ and define the lower asymptotic density of
$S$ as $\liminf_{n\to\infty}\rho_n$. The squares $Q_n$ are precisely
the king-grid balls about the origin. Centering them at any other
fixed site changes the density by $O(1/n)$. Jean and Seo take the
upper limit over these balls in defining their density parameter
$\mathrm{RED{:}LD}(K)$. They prove the lower bound $3/11$ and give a
periodic construction of density $5/16$~\cite[print Theorem~4.2,
Figure~2(b) and Table~1, and arXiv v2 Theorem~4.2 and proof of
Corollary~4.1]{jean-seo-king}. Salo and Törmä record this interval under
the name $\alpha_2$ and report of their periodic search that
\lq\lq We were not able to improve on any of the densities\rq\rq~\cite[pp.~332--333]{salo-torma}.
They define the minimum over sets whose density limit
exists~\cite[Definition~3.1]{salo-torma}. Our lower bound applies
even to the lower limit, and the attaining sets have a density limit.
Thus all three conventions give $\mathrm{RED{:}LD}(K)=\alpha_2=5/16$.

We describe two families of sensor sets. Rows and columns are indexed
by all integers, in that order in a coordinate pair.
Figure~\ref{fig:families} gives examples.

\smallskip
\noindent\textbf{Bands.}
For each $i\in\mathbb Z$, band $i$ consists of rows $4i$ through $4i+3$,
with row $4i$ empty. In row $4i+1$, place sensors
in columns with residues $a_i,a_i+1$ modulo four. In row $4i+3$, use
the pair $b_i,b_i+1$, where $b_i=a_i+s_i$ and each $s_i$ can be
chosen independently from $\{-1,1\}$. In row $4i+2$, use the single
residue missed by both pairs. Thus each group of four consecutive
columns meets a band in five sensors. Require $a_{i+1}=b_i+2$ modulo
four. Jean and Seo's Figure~2(b) uses $s_i=+1$ for all $i$ and
$a_0=3$ when the top-left site is $(0,0)$ and rows and columns
increase down and to the right~\cite{jean-seo-king}.

\smallskip
\noindent\textbf{Sublattices.}
Place a sensor at each site $(2i,2j)$ and leave every site of mixed
parity empty. Identify each remaining site $(2i+1,2j+1)$ with $(i,j)$
on a scaled grid. Place exactly one sensor in every overlapping
square $\{i,i+1\}\times\{j,j+1\}$ of that grid. Equivalently, up to interchanging axes,
choose a row parity on the scaled grid. On each row of that parity
choose the even or the odd columns independently and place sensors
there. Leave the other scaled rows empty.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.78\linewidth]{../data/optima.pdf}
\caption{Sample band and sublattice placements. A filled circle is a
sensor. In each panel take the top-left site as $(0,0)$, with rows
increasing downward and columns to the right. The left panel shows
bands 0 through 2. The outlined window
starts at $(4,4)$ and, like every four-by-four window in either
family, has five sensors. In the right panel the smaller circles
are the sensors on odd-odd sites.}
\label{fig:families}
\end{figure}

\begin{theorem}\label{thm:minimum}
Every redundant locating-dominating set on the infinite king grid has
lower asymptotic density at least $5/16$. The band and sublattice families,
including their translates and those obtained by interchanging axes,
are redundant and satisfy $\lim_{n\to\infty}\rho_n=5/16$.
\end{theorem}

For a base $x\in\mathbb Z^2$, the four-by-four window at $x$ is
the restriction to $x+\{0,1,2,3\}^2$. Let $B_n$ count the windows
based at $x\in Q_n$ whose patterns occur in neither family, allowing
translations and interchange of axes. A set is doubly periodic if
it has two linearly independent periods.

\begin{theorem}\label{thm:classification}
The union of the two families consists exactly of the sets with
$B_n=0$ for every $n$. In other words, if every four-by-four window
of a set occurs in one of the families, the entire set belongs to a
single family. Every doubly periodic redundant set attaining
the minimum belongs to this union. In each family a set is doubly
periodic precisely when its sign or phase sequence is periodic.
\end{theorem}

\begin{theorem}\label{thm:stability}
For a redundant set, $\rho_n\to5/16$ if and only if $B_n=o(n^2)$.
The equivalence holds along every subsequence of radii tending to
infinity. A translation-invariant probability measure $\mu$ on
redundant sets has mean density $\mu(0\in S)=5/16$ precisely when
its support is contained in the union of the two families.
\end{theorem}

Each family also has uncountably many members with periods in just one
direction. Section~\ref{sec:classification} shows in addition that every
finite patch in either family occurs in a doubly periodic member and
counts the growth of the possible patches.

\section{The lower bound and near-optimal sets}

Jean and Seo characterize redundancy by domination and separation
conditions~\cite[Theorem~2, arXiv v1]{jean-seo-redundant}. Here is a
closed-neighborhood restatement of their characterization and of its
pairwise reformulation in their king-grid paper~\cite[print
Corollary~1.5 and arXiv v2 Corollary~1.1]{jean-seo-king}.
Redundancy requires at least two sensors in $B(u)$ for every site $u$.
For every distinct pair $u,v$, it also requires at least two sensors in
\[
\{u,v\}\cup(B(u)\mathbin{\triangle}B(v)).
\]
If a tested set has at most one sensor,
remove that sensor if present. The
surviving placement then fails domination at $u$ in the first case,
or fails to distinguish two sites outside the remaining set in the
second. Conversely, after any one removal a surviving sensor in the
second tested set is at one of the two sites or distinguishes their
signatures. At king-grid distance at least three the two neighborhoods are
disjoint, so domination suffices for pairs that far apart.

Call a four-by-four binary array $p$ admissible if the four central sites
pass the domination test and each pair of them passes the separation
test. Their whole neighborhoods lie within $p$. The integer $T(p)$
encodes the top strip (rows 1--3) and $D(p)$ encodes the bottom strip
(rows 2--4), in each case reading
row by row, with the first entry the least significant of 12 bits.
Write $L(p),R(p)$ for $T,D$ on the transpose. The vector $V$ of
4,096 integers in \texttt{data/potential.txt} in the companion
directory (see Verification) certifies the nonnegative slack
\begin{equation}\label{eq:slack}
h(p)=42(|p|-5)-V[T(p)]+V[D(p)]-V[L(p)]+V[R(p)]\ge0
\end{equation}
on all 56,122 admissible arrays. Here $|p|$ counts sensors.
The checker \texttt{checks/dual.py} tests the two inequalities above
and \texttt{checks/erasure.py} tests signatures
after each deletion and without deletion. Both enumerate all $2^{16}$
arrays and verify~\eqref{eq:slack} in integer arithmetic. In the
linear program underlying the certificate, the variables are
frequencies of admissible windows, and the objective is to minimize
the average number of sensors per window. After summing over windows with a
given strip, its top and bottom frequencies must agree, as must
its left and right frequencies. The dual assigns values to these
strip-balance constraints. This follows the automated discharging
approach of Stolee~\cite[\S~4, arXiv v1]{stolee} and Salo and
Törmä~\cite[\S~7.2, arXiv v1]{diddy}. Jean and Seo's $3/11$ lower bound
also uses discharging, with Slater's share as the initial
charge~\cite[print \S~3 and Theorem~4.2]{jean-seo-king}. The proof
here uses the supplied integers and their verification.

In a redundant set let $p_x$ be the window based at $x$. On summing
\eqref{eq:slack} over $x\in Q_n$, each bottom strip cancels the top
strip one row down whenever both window bases lie in $Q_n$. The right
and left strips cancel one column apart. The uncanceled terms lie on
the four sides of the square of bases. In the same sum each sensor in
the interior of $Q_n$ away from its boundary is counted sixteen
times. Only sites within three rows or columns of the boundary can
have a different multiplicity from $16\boldsymbol{1}_{Q_n}$. Both
errors are uniformly $O(n+1)$ since $V$ and the window size are fixed.
Thus
\begin{equation}\label{eq:sum}
\sum_{x\in Q_n} h(p_x)
=42(16\rho_n-5)|Q_n|+O(n+1).
\end{equation}
Nonnegativity gives $\rho_n\ge 5/16-O(1/n)$, so
$\liminf_{n\to\infty}\rho_n\ge 5/16$.

There are 176 admissible windows with zero slack. An east neighbor has
its first three columns equal to the original window's last three
columns. A south neighbor has its first three rows equal to the
original's last three rows. West and north reverse the respective
relations. At each round, remove simultaneously all windows lacking a
neighbor in any one of the four directions among the currently
remaining windows. Successive sizes are 96, 80 and 80. Write $E$ for the
final 80 windows, listed in \texttt{data/equality.txt}. They each
contain five sensors. The checkers find exactly
104 five-by-five arrays with all four subwindows in $E$ and verify
redundancy among their nine interior sites. The checker that assembles
overlapping windows also verifies agreement at every shared cell.
Every pair at distance at
most two fits in the interior of such a five-by-five window of the plane.
Thus any set with all windows in $E$ is redundant and has density
$5/16$ by counting sensors.

Any window outside $E$ in a redundant set has a window of positive
slack within Manhattan distance two, or at most two axial unit steps.
Indeed, a window removed on either pass
has an actual neighbor already excluded at the preceding stage. Each
positive-slack window can account for at most $1+4+8=13$ bases,
the number at Manhattan distance at most two. Let $B'_n$ count the
windows outside $E$ based in $Q_n$. Section~\ref{sec:classification}
will identify $B'_n$ with $B_n$. By integrality and~\eqref{eq:sum},
\[
 B'_n\le 13\sum_{x\in Q_{n+2}}h(p_x)
     \le 13\cdot42(16\rho_n-5)|Q_n|+O(n+1).
\]
Conversely, $\sum_{x\in Q_n} (|p_x|-5)$ has absolute value at most $11B'_n$,
since windows in $E$ contribute zero. Counting sensors as before proves
the equivalence of convergence to $5/16$ and $B'_n=o(n^2)$, including
along subsequences. A density minimizer can still have exceptional
windows. For example, adding a sensor at one empty site of a member of
either family preserves redundancy and density, and every window
containing the added sensor now has six sensors.

On a doubly periodic set every occurring window has positive
frequency. For a translation-invariant probability measure on redundant
sets, the expected slack of one window is $42(16\mu(u\in S)-5)$
for any fixed site $u$. At equality the slack vanishes almost surely
at every base, so all windows survive the pruning. The condition of
having all windows in $E$ defines a closed set in the product topology
and hence contains the support. Conversely, on this set every window
has five sensors, giving mean density $5/16$ under any invariant measure.

\section{Classification from the equality windows}\label{sec:classification}

For a window, count the sensors in each row from top to bottom and in
each column from left to right. A count vector has type $A$ if it is
a cyclic rotation of $(0,2,1,2)$ and type $B$ if it is a cyclic rotation
of $(2,1,1,1)$. We list the row type first. The finite checks give
the following facts about $E$.
\begin{enumerate}
\item The row and column count types are $AA$ (16 windows), $AB$
(32), or $BA$ (32). Overlapping axial neighbors have the same type.
\item Every $AA$ window consists of four sensors of a common row and
column parity and one sensor of the opposite parity in both coordinates.
The common parity agrees in absolute coordinates across each overlap.
All sixteen choices of the common parity and opposite site occur.
\item An $AB$ window has a unique east neighbor, obtained by cyclically
shifting its columns left by one. If the first row is empty, the eight
possible windows are the four-column restrictions of a band. If
the second row is empty, the two
occupied column residues in the row immediately above it are the
complement of the two in the row immediately below it. Four-by-four
windows cut from two adjacent bands,
over all starting residues and signs, exhaust the $AB$ windows.
\end{enumerate}

The first fact fixes the type throughout the set. In type $AA$, translate
the common parity to even-even. Each site belongs to a four-by-four
window, so item 2 forces every even-even site to contain a sensor
and every site of mixed parity to be empty. Every consecutive pair
of odd rows and of odd columns fits in a four-by-four window, so there
is exactly one sensor in each scaled two-by-two square. To obtain the
phase description, let $x_{ij}$ be the bits on the scaled grid. For each pair of successive
rows $i,i+1$, the column sums $x_{ij}+x_{i+1,j}$ alternate between zero
and one. Write $\sigma_i$ for the parity of the columns on which
this sum is one. If $\sigma_i$ stays fixed across all row pairs, every
second column is empty, and the others alternate independently. If
$\sigma_i$ changes across a shared row, that row is empty because the two sum
sequences have disjoint supports. The rows immediately above and below
it alternate. Each alternating row forces its remaining neighbor to
be empty, since the sum sequence for that pair has its ones wherever the
alternating row has ones. This propagates in both directions, yielding
independent phases on alternate rows. Conversely either construction has
one sensor in every scaled two-by-two square, and all original
four-by-four windows then belong to $E$ by the second fact.

In type $AB$, the east shift forces horizontal period four. On each
vertical step the row count vector rotates by one, since both windows
contain five sensors and their three common rows are fixed. Thus every fourth
row is empty. The windows beginning on empty rows give the individual
bands, and the complementary pairs on either side of the next empty
row give $a_{i+1}=b_i+2$. The last finite check in item 3 proves the
converse, since any four consecutive rows meet at most two bands.
Transposition gives type $BA$. The converse constructions show that
each of these 80 windows occurs in the families. Thus $B'_n=B_n$.
This proves the density and stability claims, the local description
of the families and the classification of doubly periodic optima.

Both families have a horizontal period. A period with a nonzero row
component takes bands, or selected sublattice rows, to one another.
For bands it preserves the sign sequence. For sublattice rows it either
preserves the phase sequence or exchanges the two values simultaneously.
In the latter case doubling the period preserves the sequence.
Conversely, four repeats of a sign period cancel any drift in $a_i$.
A phase period directly gives a vertical period of the sublattice set.
Nonperiodic binary sequences therefore give uncountably many members
with periods in just one direction in each family.

\begin{proposition}
Every finite patch of either family occurs in a doubly periodic member.
The number of square patterns of side length $m$ in the union of the
families grows as $\exp(\Theta(m))$.
\end{proposition}

\begin{proof}
For the bands, repeat a word containing the needed signs four times
to ensure zero net drift modulo four. For the sublattice family, repeat
the needed phases. Independent band signs
give the lower bound. For the upper bound, the first three rows and
first three columns determine all other bits in reading order by the
rule of five sensors in each four-by-four square.
\end{proof}

\section*{Verification}

The \href{https://github.com/6/clank-lab/tree/king-grid-redundant-location-v1/results/king-grid-redundant-location}{versioned companion directory}
contains the certificate and the checkers. The strip potential
$V$ is in \texttt{data/potential.txt} and the list of 80 equality
windows is in \texttt{data/equality.txt}. Their SHA-256 digests,
in that order, are
\begin{quote}
\small\ttfamily
18ee2afe94f29ebafb2850889a8c6794ee74d42610f8944f19846aea81ffccca\\
b6905a995b1969de16d98947542a780ba566f642656aab5cb6125bd46b13099a
\end{quote}
From the companion directory, run \texttt{sh checks/verify.sh} with
Python 3.10 or later and standard Unix tools. It runs
\texttt{checks/dual.py} and \texttt{checks/erasure.py}, compares the
local verdicts, exact slacks and five-by-five extensions, and tests that
both programs reject a changed potential. The comparison prints
\texttt{all verdicts, slacks and extensions agree}. The accompanying
\texttt{checks/README.md} identifies the functions checking each
finite assertion.

\section*{Credits}

Slater introduced locating-dominating sets and studied single-fault
tolerance~\cite{slater-location,slater-fault}. Jean and Seo introduced
and characterized redundant locating-dominating sets in
\emph{Discrete Applied Mathematics}~\cite{jean-seo-redundant}.
Their king-grid paper establishes the earlier lower bound and gives
the construction attaining $5/16$~\cite{jean-seo-king}. Salo and Törmä
recorded the unresolved interval and tested periodic constructions~\cite{salo-torma}.
The local density certificate uses the automated discharging method
developed by Stolee and by Salo and Törmä in Diddy~\cite{stolee,diddy}.

\end{document}